\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P11},pdfsubject={DOI: 10.5281/zenodo.23355657},pdfkeywords={CF Dependence, P11, 10.5281/zenodo.23355657}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ep}{\varepsilon}

\newcommand{\Hub}{\mathcal H}

\begin{document}

\title[Truncation, sampling, and Huber geometry]{Truncation, Sampling, and Huber Geometry for Supremum Characteristic-Function Independence Testing}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355657}{10.5281/zenodo.23355657}.}
\date{13 October 2026}

\begin{abstract}
We study a fixed-window supremum characteristic-function statistic for mutual independence.  The frequency window is structural rather than merely computational: for generic even empirical samples with scalar blocks and absolutely continuous marginal laws, unrestricted maximization reaches the sharp population ceiling independently of the data-generating dependence, whereas every fixed window has an explicit $n^{-1/2}$ uniform deviation bound.  In the two-block problem we combine an exact correlated-Rademacher product $\chi^2$ identity with the sharp Huber contaminated-null envelope.  The envelope has a boundary-to-interior contact bifurcation at contamination $1/2$, but this is not the clean-law identifiability threshold.  Using the classical total-variation criterion for intersections of Huber neighbourhoods, we construct clean-law overlap obstructions and identify the exact full-range attainment threshold $1-1/\sqrt2$: at and above this level a clean law with dependence one can be observationally indistinguishable from an independent clean law.  For fixed support and frequency geometry we give a robust Huber minimax separation rate $\Theta(\ep+n^{-1/2})$ near $(\ep,n^{-1/2})=(0,0)$. In the separate complete-row replacement model, we establish the rate $\Theta(\eta+n^{-1/2})$, with explicit sensitivity and clean-overlap lower bounds.  The exact finite-contamination clean-overlap profile remains open, but we prove its sharp small-contamination first-order coefficient $3\sqrt3$; the binary lower curve of Theorem~\ref{thm:cleanoverlap} is not optimal.
\end{abstract}
\maketitle

\section{The statistic and the statistical experiments}\label{sec:setup}
Let $X=(X_1,\ldots,X_d)$, with $X_j\in\R^{p_j}$ and $p=\sum_jp_j$.  For a law $P$ write
\[
 \Delta_P(t)=\varphi_P(t)-\prod_{j=1}^d\varphi_{P_j}(t_j),
 \qquad
 D_T(P)=\sup_{\|t\|_2\le T}|\Delta_P(t)|.
\]
The untruncated population functional $D_\infty$ vanishes exactly under mutual independence.  Its sharp unrestricted ceiling is
\[
 C_d=\max_{0\le\theta\le\pi/d}
 \{\cos^d\theta-\cos(d\theta)\};
\]
we use the sharp value and its universal upper bound from the companion profile paper~\cite[Theorem~4.1]{CFProfile}.

Two contamination experiments will be kept distinct.  In the Huber model the observed law belongs to
\[
 \Hub_\ep(P)=\{(1-\ep)P+\ep R:R\ \hbox{a probability law}\}.
\]
In the row-replacement model an adversary changes complete sample rows.  A deterministic sensitivity estimate for the latter model does not by itself give its minimax testing theory.

Throughout, total variation is normalized by
\[
 \TV(P,Q)=\frac12\|P-Q\|_{\mathrm{var}}.
\]

\paragraph{The proof mechanism.}
There is a structural reason for restricting frequencies in a sample-based
independence test.  An unrestricted frequency can assign almost arbitrary
phases to finitely many generic observations.  Consequently, a finite sample
may imitate the extremal population phase configuration even when the data
come from an independent law.  A fixed window prevents that artificial phase
interpolation and permits concentration at the usual sampling scale.  We
first isolate the saturation mechanism and then prove the bounded-window
estimate.  The following parity refinement explains why the number of rows
matters for more than two blocks.

\section{Why a fixed frequency window is structural}\label{sec:window}

\begin{proposition}[Untruncated empirical degeneracy]\label{prop:degenerate}
Let $N$ be even and let $x_{rj}$, $1\le r\le N$, $1\le j\le d$, be scalar observations.  Suppose that for every coordinate $j$ the numbers $x_{1j},\ldots,x_{Nj}$ are linearly independent over $\mathbb Q$.  Then
\[
 \sup_{t\in\R^d}\left|
 \frac1N\sum_{r=1}^N e^{i\sum_jt_jx_{rj}}
 -\prod_{j=1}^d\frac1N\sum_{r=1}^N e^{it_jx_{rj}}
 \right|=C_d.
\]
Consequently, for i.i.d. sampling with absolutely continuous scalar marginals, the equality holds almost surely for every even sample size.
\end{proposition}
\begin{proof}
For each coordinate $j$, Kronecker's approximation theorem makes
\[
 t_j\longmapsto
 (e^{it_jx_{1j}},\ldots,e^{it_jx_{Nj}})
\]
dense in $\mathbb T^N$.  The sharp extremizer for $C_d$ is a fair two-phase law with one common sign across all coordinates.  Because $N$ is even, assign each of its two phase vectors to exactly $N/2$ rows.  Coordinatewise density approximates this empirical phase configuration arbitrarily well, so continuity gives the lower bound $C_d$.  The universal population bound gives the reverse inequality.  Under an absolutely continuous scalar marginal, every nontrivial integer relation among the $N$ observations has probability zero; a countable union completes the almost-sure statement.
\end{proof}

\paragraph{Why parity enters.}
For $d\ge3$, the sharp population configuration needs two phases with
exactly equal probability, whereas an empirical measure gives each row
mass $1/N$.  The obstruction is therefore a mismatch of weights, not a
failure of Kronecker approximation.  In two blocks a different phase
configuration avoids that obstruction altogether.

\begin{proposition}[Parity of unrestricted empirical saturation]\label{prop:empirical-odd-parity}
Under the rational-independence hypotheses of Proposition~\ref{prop:degenerate},
for two scalar blocks the unrestricted empirical supremum equals $C_2=1$
for every $N\ge2$, whether $N$ is even or odd.  For $d\ge3$ and
odd $N$, it is strictly smaller than $C_d$.  For fixed $d\ge3$ the
shortfall for odd $N$ is at most $O_d(N^{-2})$; this is an upper bound
on the shortfall, not a matching lower bound.
\end{proposition}
\begin{proof}
Kronecker approximation reduces the unrestricted supremum to a
maximum over the compact torus $\mathbb T^{dN}$ of $N$ equally weighted
feature rows. For $d=2$ choose $N$-th roots of unity for the first
coordinate and their conjugates in the second. Both sample means vanish
and the mean of their products equals one. For $d\ge3$, equality with
$C_d$ would force, by the equality theorem of the companion profile
paper~\cite[Theorem~4.3]{CFProfile}, exactly two feature-phase vectors occurring
with probabilities $1/2$ each. No odd uniform $N$-row law can have
those masses; compactness makes the strict gap quantitative for each
fixed $N$.
For the shared two-phase construction, replacing the $+$-phase mass $q$ by $1-q$ conjugates the defect: $\Delta(1-q,\theta)=\overline{\Delta(q,\theta)}$. Thus its modulus is even about $q=1/2$.
For its order, assign the two common-sign phase vectors respectively
$(N+1)/2$ and $(N-1)/2$ times. The defect at the optimal fair-sign
angle is a smooth even function of the mass imbalance $1/(2N)$, and
its first derivative there vanishes by symmetry. Taylor's theorem
therefore gives $C_d-D_{N,d}=O_d(N^{-2})$ for the unrestricted empirical
maximum $D_{N,d}$.
\end{proof}

Thus unrestricted empirical maximization can erase the signal rather than reveal it.  We now impose a fixed window and a bounded-support condition
\[
 \|X\|_2\le R\qquad\hbox{almost surely}.
\]
From $n$ i.i.d. observations define the empirical defect $\widehat\Delta_n$ and
\[
 \widehat D_T=\sup_{\|t\|_2\le T}|\widehat\Delta_n(t)|.
\]
For $|z_j|,|w_j|\le1$ we repeatedly use
\begin{equation}\label{eq:telescoping}
 \left|\prod_jz_j-\prod_jw_j\right|
 \le\sum_j|z_j-w_j|.
\end{equation}

\begin{lemma}[One empirical characteristic function]\label{lem:onecf}
Let $Z\in\R^q$ satisfy $\|Z\|_2\le R$ almost surely.  For $0<\delta<1$, with probability at least $1-\delta$,
\[
 \sup_{\|t\|_2\le T}|\widehat\varphi_n(t)-\varphi(t)|
 \le
 u_n(\delta;T,R)
 :=\frac{8TR}{\sqrt n}+
 \sqrt{\frac{2\log(1/\delta)}n}.
\]
\end{lemma}
\begin{proof}
For the real and imaginary parts use $\psi(s)=\cos s-1$ and $\psi(s)=\sin s$.  Both are one-Lipschitz and vanish at zero.  Symmetrization and the absolute-value contraction inequality give, for each part,
\[
 \E\sup_{\|t\|\le T}|(P_n-P)\psi(\langle t,Z\rangle)|
 \le\frac{4T}{n}\E\left\|\sum_{l=1}^n\epsilon_lZ_l\right\|_2
 \le\frac{4TR}{\sqrt n}.
\]
Adding the two parts bounds the expected complex supremum by $8TR/\sqrt n$; the absolute-value contraction step is classical~\cite{LedouxTalagrand}.  Replacing one observation changes the complex supremum by at most $2/n$, so the bounded-differences inequality~\cite{BLM} yields the displayed deviation term.  Continuity allows a countable dense frequency set.
\end{proof}

Define
\[
 \rho_n^{\mathrm{Rad}}(\gamma)
 =(d+1)u_n\!\left(\frac{\gamma}{d+1};T,R\right).
\]

\begin{theorem}[Fixed-window concentration]\label{thm:fixedwindow}
For every $0<\gamma<1$,
\[
 \Pr\left\{
 \sup_{\|t\|\le T}|\widehat\Delta_n(t)-\Delta_P(t)|
 \le\rho_n^{\mathrm{Rad}}(\gamma)
 \right\}\ge1-\gamma.
\]
Consequently,
\[
 |\widehat D_T-D_T(P)|\le\rho_n^{\mathrm{Rad}}(\gamma)
\]
on the same event.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:onecf} to the joint characteristic function and to the $d$ marginal characteristic functions with failure probability $\gamma/(d+1)$.  Use \eqref{eq:telescoping} and a union bound.
\end{proof}
\begin{remark}[Relation to previous ECF estimates]
Fixed-window empirical-CF concentration is classical.  In particular, Daniu\v{s}is et al.~\cite[Theorem~3]{Daniusis} establish a related concentration result under finite second moments.  The explicit bound above uses bounded support, extends to $d$ blocks, and has directly displayed constants; we do not claim the concentration principle itself as new.
\end{remark}

\begin{proposition}[Sensitivity to complete-row replacement]\label{prop:rows}
If two samples of size $n$ differ in at most $r$ complete rows, then
\[
 \boxed{
 |\widehat D_T(z)-\widehat D_T(z')|
 \le\frac{2(d+1)r}{n}.}
\]
\end{proposition}
\begin{proof}
At each frequency, replacement of $r$ rows changes the empirical joint characteristic function by at most $2r/n$, and changes each empirical marginal characteristic function by at most $2r/n$.  Formula~\eqref{eq:telescoping} gives another $2dr/n$ for the marginal product.  Taking the supremum preserves the bound.
\end{proof}

\begin{remark}
The $n^{-1/2}$ rate is structural.  The coefficient $8$ in Lemma~\ref{lem:onecf} is only the constant produced by a direct symmetrization and contraction argument.  Proposition~\ref{prop:rows} is a deterministic sensitivity statement; the matching-order minimax theory for fixed two-block geometry is established below, while sharp constants remain open.
\end{remark}

\section{The sampling obstruction}\label{sec:sampling}
For two scalar blocks define
\[
 P_\rho(x,y)=\frac14(1+\rho xy),
 \qquad x,y\in\{-1,1\},\quad |\rho|\le1.
\]
Its marginals are uniform and
\begin{equation}\label{eq:binarycf}
 \Delta_{P_\rho}(t,s)=-\rho\sin t\sin s.
\end{equation}
Hence $D_T(P_\rho)=|\rho|$ whenever $T\ge\pi/\sqrt2$.

\begin{lemma}[Exact product $\chi^2$ identity]\label{lem:chisquare}
With $P_0$ the product law,
\[
 \chi^2(P_\rho,P_0)=\rho^2,
 \qquad
 \chi^2(P_\rho^{\otimes n},P_0^{\otimes n})
 =(1+\rho^2)^n-1.
\]
\end{lemma}
\begin{proof}
Under $P_0$ the likelihood ratio is $1+\rho XY$, whose second moment is $1+\rho^2$.  Product likelihoods multiply.
\end{proof}

For $0<\alpha,\beta<1$ with $\alpha+\beta<1$, put
\[
 c_{\alpha,\beta}=1-\alpha-\beta,
\]
\[
 r_n(\alpha,\beta)
 =\sqrt{\bigl(1+4c_{\alpha,\beta}^2\bigr)^{1/n}-1},
 \qquad
 \underline r_n=\min\{1,r_n\}.
\]

\begin{theorem}[Explicit finite-sample sampling obstruction]\label{thm:sampling}
Assume $T\ge\pi/\sqrt2$.  Every level-$\alpha$ independence test has an alternative in the correlated-Rademacher family with
\[
 D_T=\underline r_n
\]
and power at most $1-\beta$.  Moreover,
\[
 r_n(\alpha,\beta)
 \sim
 \sqrt{\frac{\log(1+4c_{\alpha,\beta}^2)}n}.
\]
\end{theorem}
\begin{proof}
For any test $0\le\psi\le1$ with $\E_{P_0^{\otimes n}}\psi\le\alpha$,
\[
 \E_{P_\rho^{\otimes n}}\psi
 \le\alpha+\TV(P_\rho^{\otimes n},P_0^{\otimes n}).
\]
If $r_n\le1$, Lemma~\ref{lem:chisquare} and
$\TV\le\tfrac12\sqrt{\chi^2}$ give the conclusion with $\rho=r_n$.

Suppose $r_n>1$.  Then $1+4c_{\alpha,\beta}^2>2^n$, so, because $c_{\alpha,\beta}<1$, necessarily $n\le2$.  For $\rho=1$, the law $P_1^{\otimes n}$ is $P_0^{\otimes n}$ conditioned on the event $X_lY_l=1$ for every $l$, whose null probability is $2^{-n}$.  Hence
\[
 \TV(P_1^{\otimes n},P_0^{\otimes n})=1-2^{-n}.
\]
When $n=1$, the condition $r_n>1$ implies $c_{\alpha,\beta}>1/2$; when $n=2$, it implies $c_{\alpha,\beta}>\sqrt3/2>3/4$.  Thus $1-2^{-n}\le c_{\alpha,\beta}$ in both cases.  The asymptotic formula follows by expanding the exponential.
\end{proof}

\section{Sharp contaminated-null geometry}\label{sec:nullgeometry}
For two blocks, let
\[
 M=(1-\ep)P+\ep Q,
\]
where $P=P_X\otimes P_Y$ is the clean independent law and $Q$ is arbitrary.  At one fixed frequency write the unit-modulus features as $U,V$, and let
\[
 \Delta_S=\Cov_S(U,V).
\]

\begin{theorem}[Sharp envelope, contact bifurcation and equality skeleton]\label{thm:envelope}
For every $0\le\ep\le1$,
\[
 |\Delta_M|\le b_{\mathrm{null}}(\ep),
 \qquad
 b_{\mathrm{null}}(\ep)=
 \begin{cases}
 4\ep(1-\ep),&0\le\ep\le1/2,\\
 1,&1/2\le\ep\le1.
 \end{cases}
\]
The bound is sharp for every fixed $T>0$ when support is unrestricted: the equality phases can be realized by appropriately scaled real-valued atoms at a nonzero frequency in the window. Consequently $D_T(M)\le b_{\mathrm{null}}(\ep)$ under the contaminated clean-independence null.

For $0<\ep<1$, if $r=|\E_QU|$, $s=|\E_QV|$ and
\[
 F_\ep(z)=1-z^2+(1-\ep)(1+z)^2,
\]
then the contact modulus is
\[
 z_c(\ep)=
 \begin{cases}
 1,&0<\ep\le1/2,\\
 (1-\ep)/\ep,&1/2<\ep<1,
 \end{cases}
\]
and the exact scalar slack is
\[
 H_\ep-F_\ep(z)=
 \begin{cases}
 2(1-2\ep)(1-z)+\ep(1-z)^2,&\ep<1/2,\\
 \tfrac12(1-z)^2,&\ep=1/2,\\
 \ep(z-z_c)^2,&\ep>1/2,
 \end{cases}
\]
where $H_\ep=\max_{0\le z\le1}F_\ep(z)$.

For $0<\ep\le1/2$, equality forces both contaminating features and both clean features to be deterministic, with opposite phases.  For $\ep>1/2$ a canonical two-atom extremizer exists, but no complete equality-law classification is asserted.
\end{theorem}
\begin{proof}
Write
\[
 u_0=\E_PU,\quad v_0=\E_PV,\qquad
 u=\E_QU,\quad v=\E_QV.
\]
Because the clean covariance vanishes,
\[
 \Delta_M
 =\ep\Delta_Q+\ep(1-\ep)(u-u_0)(v-v_0).
\]
Cauchy--Schwarz and $|u_0|,|v_0|\le1$ give
\[
 \frac{|\Delta_M|}{\ep}
 \le
 \sqrt{(1-r^2)(1-s^2)}
 +(1-\ep)(1+r)(1+s)
 \le\sqrt{F_\ep(r)F_\ep(s)}.
\]
The quadratic $F_\ep$ has unconstrained maximizer $(1-\ep)/\ep$.  Maximizing it on $[0,1]$ gives the displayed contact point, the envelope, and the three exact slack formulas.

For $\ep\le1/2$, equality requires $r=s=1$.  A unit-modulus variable whose mean has modulus one is deterministic.  Equality in $|u-u_0|\le1+r$ then forces the clean deterministic phases to be opposite to the contaminating phases.  These two opposite feature atoms attain $4\ep(1-\ep)$.

For $\ep>1/2$, take the clean feature pair at $(-1,-1)$ and let $Q$ be supported on $(1,1)$ and $(-1,-1)$ with mean modulus $(1-\ep)/\ep$.  The observed law is the balanced two-point law and has covariance one.
\end{proof}

\begin{corollary}[Quantitative near-contact rigidity]\label{cor:nearcontact}
Let
\[
 \eta=b_{\mathrm{null}}(\ep)-|\Delta_M|.
\]
For $0<\ep<1/2$, define
\[
 D_{\mathrm{ph}}^2
 =\inf_{|a|=|b|=1}
 \E_Q\bigl(|U-a|^2+|V-b|^2\bigr).
\]
Then
\[
 D_{\mathrm{ph}}^2
 \le\frac{4\eta}{\ep(1-2\ep)}.
\]
At $\ep=1/2$,
\[
 D_{\mathrm{ph}}\le2(8\eta)^{1/4}.
\]
For $\ep>1/2$,
\[
 \sqrt{(r-z_c)^2+(s-z_c)^2}
 \le\frac{2\sqrt\eta}{\ep}.
\]
\end{corollary}
\begin{proof}
Since
\[
 \sqrt{F_\ep(r)F_\ep(s)}
 \ge H_\ep-\eta/\ep
\]
and both factors are at most $H_\ep$, each satisfies
\[
 H_\ep-F_\ep(r),\ H_\ep-F_\ep(s)
 \le2\eta/\ep.
\]
Insert the three exact slack formulas from Theorem~\ref{thm:envelope}.  Finally use
\[
 \inf_{|a|=1}\E_Q|U-a|^2=2(1-|\E_QU|).
\]
\end{proof}

\begin{remark}
The scalar contact coordinate determines the sharp value and whether the contact is boundary or interior.  It does not identify the full equality law: even in the subcritical regime the two deterministic phases may vary over $\mathbb T^2$.
\end{remark}

\section{Clean-law overlap geometry}\label{sec:overlap}
In this section $P,Q$ range over unrestricted-support laws on $\mathbb R^2$; this differs from the bounded-support concentration experiment of Section~\ref{sec:window} and the fixed-support minimax experiment of Section~\ref{sec:minimax}.
The contaminated-null envelope describes observed laws generated from an independent clean source.  It is not, by itself, the largest clean dependence compatible with the same observation.  That question is governed by intersections of Huber neighbourhoods.

The intersection criterion below is the classical total-variation geometry of Huber contamination; compare the general decision-theoretic modulus in Chen, Gao, and Ren~\cite[Theorem~3.2]{ChenGaoRen}.  We include its short proof to fix the normalization.
\begin{lemma}[Intersection of Huber neighbourhoods]\label{lem:huberintersection}
For $0\le\ep<1$ and arbitrary probability laws $P,Q$,
\[
 \boxed{
 \Hub_\ep(P)\cap\Hub_\ep(Q)\ne\varnothing
 \iff
 \TV(P,Q)\le\frac{\ep}{1-\ep}.}
\]
\end{lemma}
\begin{proof}
For $\ep=0$, the intersection consists of $P=Q$, exactly when $\TV(P,Q)=0$; hence assume $0<\ep<1$.
Let $P\vee Q$ be the least measure dominating both $P$ and $Q$.  With respect to a common dominating measure its density is the pointwise maximum of the two densities, and
\[
 (P\vee Q)(\Omega)=1+\TV(P,Q).
\]
If $M$ belongs to both Huber neighbourhoods, then it dominates $(1-\ep)P$ and $(1-\ep)Q$, so
\[
 1=M(\Omega)\ge(1-\ep)(1+\TV(P,Q)).
\]
Conversely, if this inequality holds, start with $(1-\ep)(P\vee Q)$ and add any nonnegative measure of the remaining mass to obtain a probability $M$.  Then
\[
 \frac{M-(1-\ep)P}{\ep},
 \qquad
 \frac{M-(1-\ep)Q}{\ep}
\]
are probability laws, proving membership in both neighbourhoods.
\end{proof}

For $0\le\delta\le\sqrt2-1$ define
\[
 \omega(\delta)
 =\delta\bigl(2+2\sqrt{1-2\delta}-\delta\bigr).
\]
Also put
\[
 \ep_c=1-\frac1{\sqrt2},
 \qquad
 \delta_c=\frac{\ep_c}{1-\ep_c}=\sqrt2-1.
\]

\begin{theorem}[Clean overlap and the exact complete-collapse threshold]\label{thm:cleanoverlap}
Assume $T\ge\pi/\sqrt2$.

If $0\le\ep\le\ep_c$ and
\[
 \delta=\frac{\ep}{1-\ep},
\]
there exist an independent clean law $Q_\delta$, a clean law $P_\delta$ (dependent when $\delta>0$), and one observed law common to their Huber neighbourhoods such that
\[
 \TV(P_\delta,Q_\delta)=\delta,
 \qquad
 D_T(P_\delta)=\omega(\delta).
\]
This construction is not tied to the height of the contaminated-null envelope.  For example, at $\ep=1/4$ it yields
\[
 D_T(P_\delta)=\frac59+\frac{2}{3\sqrt3}>\frac34=b_{\mathrm{null}}(1/4).
\]

Moreover,
\[
 \boxed{
 \exists\ P,Q\ \hbox{with }Q\hbox{ independent},\ D_T(P)=1,
 \ \Hub_\ep(P)\cap\Hub_\ep(Q)\ne\varnothing
 \iff
 \ep\ge\ep_c.}
\]
Thus $\ep_c=1-1/\sqrt2$ is the exact contamination level at which the entire clean dependence range collapses.
\end{theorem}
\begin{proof}
Let $0\le\delta\le\delta_c$ and
\[
 u=\frac{1+\sqrt{1-2\delta}}2.
\]
On $\{-1,1\}^2$, define the dependent law
\[
 P_\delta\{(1,-1)\}=u^2,
 \qquad
 P_\delta\{(-1,1)\}=1-u^2.
\]
Let $Q_\delta$ be the product law satisfying
\[
 Q_\delta\{X=1\}=u,
 \qquad
 Q_\delta\{Y=-1\}=u.
\]
The two laws coincide on $(1,-1)$, and direct summation gives
\[
 \TV(P_\delta,Q_\delta)=2u(1-u)=\delta.
\]
Since $Y=-X$ under $P_\delta$,
\[
 D_T(P_\delta)
 =|\Cov_{P_\delta}(X,Y)|
 =4u^2(1-u^2)
 =\omega(\delta).
\]
Lemma~\ref{lem:huberintersection} gives the common observed law.
At $\delta=\delta_c$, $u=1/\sqrt2$ and $D_T(P_\delta)=1$.  The same pair works for every larger Huber radius, proving sufficiency of $\ep\ge\ep_c$.

For necessity, suppose $D_T(P)=1$.  The supremum is attained on the compact frequency ball.  At a maximizing frequency write the two unit-modulus features as $U,V$.  Equality in Cauchy--Schwarz forces
\[
 \E U=\E V=0,
 \qquad
 V=\zeta\overline U\quad P\text{-almost surely}
\]
for a fixed $|\zeta|=1$.

Let $\mu$ be the law of $(U,V)$ and let $\alpha\otimes\beta$ be any product law on the two feature circles.  The common part of these two measures is concentrated on common atoms of the graph $v=\zeta\bar u$.  Write $p_z$ for the graph-atom mass of $\mu$, and
\[
 a_z=\alpha\{z\},
 \qquad
 b_z=\beta\{\zeta\bar z\}.
\]
Because $\E U=0$, every $p_z\le1/2$.  Hence the common mass is at most
\[
 \sum_z\min\{1/2,a_zb_z\}.
\]
Put $c_z=\sqrt{a_zb_z}$.  Cauchy--Schwarz gives $\sum_zc_z\le1$, and set $c=\max_z c_z$.  If $c\le1/2$, then $\sum c_z^2\le1/2$.  If $1/2<c<1/\sqrt2$, concentrating the remaining mass in one coordinate gives at most
\[
 c^2+(1-c)^2\le2-\sqrt2.
\]
If $\max c_z\ge1/\sqrt2$, the capped term contributes at most $1/2$ and all remaining squares contribute at most $(1-1/\sqrt2)^2$.  In every case the common mass is at most $2-\sqrt2$.  Therefore
\[
 \TV(\mu,\alpha\otimes\beta)\ge\sqrt2-1.
\]
Data processing gives the same lower bound between the original law $P$ and every independent law $Q$.  Lemma~\ref{lem:huberintersection} now requires
\[
 \frac\ep{1-\ep}\ge\sqrt2-1,
\]
which is equivalent to $\ep\ge1-1/\sqrt2$.
\end{proof}

\begin{remark}[The envelope-height obstruction]
A simpler envelope-height construction is also valid: for every $\ep$, one can choose a dependent clean law with $D_T=b_{\mathrm{null}}(\ep)$ whose Huber neighbourhood intersects that of an independent point mass.  Theorem~\ref{thm:cleanoverlap} shows that this attained envelope height is not the maximal known clean-law obstruction.
\end{remark}

\begin{remark}[The remaining subcritical problem]\label{rem:subcritical}
Define the clean-overlap modulus
\[
 \Omega_T(\ep)
 =\sup\{D_T(P):\Hub_\ep(P)\cap\Hub_\ep(Q)\ne\varnothing
 \text{ for some independent }Q\}.
\]
Theorem~\ref{thm:cleanoverlap} proves
\[
 \Omega_T(\ep)\ge
 \omega\!\left(\frac\ep{1-\ep}\right)
 \quad(0\le\ep<\ep_c),
 \qquad
 \Omega_T(\ep)=1
 \quad(\ep\ge\ep_c).
\]
This lower bound is not exact in general.  For $T\ge\pi/\sqrt2$, at $\ep=1/17$ ($\delta=1/16$), consider the independent product law $Q=\alpha\otimes\beta$ with $\alpha\{4/3\}=1/4$, $\alpha\{7/3\}=3/4$, $\beta\{4/3\}=1/4$, and $\beta\{7/3\}=3/4$.  Replace its mass $1/16$ at $(4/3,4/3)$ by an atom of the same mass at $(0,0)$ to obtain $P$.  Then $\TV(P,Q)=1/16$ and, at $t=(\pi/2,\pi/2)$,
\[
 |\Delta_P(t)|=\left|\frac{45+3\sqrt3(16+i)}{512}\right|\approx0.250476
 >\omega(1/16)\approx0.238021.
\]
The exact finite-$\ep$ profile of $\Omega_T(\ep)$ for $0<\ep<\ep_c$ remains open; its sharp first-order constant is proved in Proposition~\ref{prop:sharp-overlap-slope} below. The displayed witness is a lower bound, not a formula for the exact modulus.
\end{remark}

\paragraph{Where the constant $3\sqrt3$ comes from.}
Intersecting Huber neighbourhoods imply a total-variation bound on the
two clean laws.  The difference of their characteristic-function defects
can then be written in terms of two signed measures and a product of
complex chords.  Its largest possible first-order variation is exactly
the diameter of this chord-product set.  The next lemma computes that
diameter geometrically; an explicit four-atom configuration realizes
its leading value.  This is why $3\sqrt3$ is natural rather than a
fitted numerical constant.

\begin{lemma}[Sharp diameter of a product of two chords]\label{lem:two-chord-diameter}
For $|m|,|n|\le1$, let
\[
 S_{m,n}=\{(u-m)(v-n):|u|=|v|=1\}.
\]
Then
\[
 \sup_{|m|,|n|\le1}\operatorname{diam}(S_{m,n})=3\sqrt3.
\]
\end{lemma}
\begin{proof}
For $u,u',v,v'$ on the unit circle the difference of the two
corresponding elements is $uv-u'v'-m(v-v')-n(u-u')$.
Its modulus is separately convex in $m$ and $n$, so the maximum over
the two closed unit disks is attained with $|m|=|n|=1$.
Rotating $u,v$ reduces the diameter to that of $S_{1,1}$.
Writing $u=e^{2ia}$, $v=e^{2ib}$, $0\le a,b\le\pi$, gives
\[
 (u-1)(v-1)=-4e^{i(a+b)}\sin a\sin b.
\]
For fixed $h=a+b\in[0,2\pi]$, this fills the radial segment
from $0$ to $z(h)=(e^{ih}-1)^2$.
Because distance is separately convex along radial segments,
the diameter is attained on the boundary curve $z(h)$.
For any $h,k$,
\[
 |z(h)-z(k)|
 \le4\sqrt{1-x^2}(1+x),
 \qquad x=\left|\cos\frac{h-k}2\right|\in[0,1].
\]
The right-hand side has maximum $3\sqrt3$ at $x=1/2$.
Equality is attained by $h=2\pi/3$, $k=4\pi/3$.
\end{proof}

\begin{proposition}[Sharp first-order Huber clean-overlap modulus]\label{prop:sharp-overlap-slope}
Suppose the two scalar blocks have unrestricted support and $T>0$.
For $0<\ep<1/2$, write $\delta=\ep/(1-\ep)$. Then
\[
 3\delta(1-\sqrt\delta)\sqrt{3+\delta}
 \le\Omega_T(\ep)
 \le\min\{1,3\sqrt3\,\delta+4\delta^2\}.
\]
If $0<\ep\le\ep_c$, the lower bound can additionally be
maximized with $\omega(\delta)$ from Theorem~\ref{thm:cleanoverlap}.
In particular,
\[
 \boxed{\displaystyle
 \lim_{\ep\downarrow0}\frac{\Omega_T(\ep)}{\ep}=3\sqrt3.}
\]
\end{proposition}
\begin{proof}
Fix a clean law $P$ and an independent clean law $Q$ with
$d=\TV(P,Q)\le\delta$. At a given frequency write
$U=e^{it_1X}$, $V=e^{it_2Y}$, $m=\E_QU$, $n=\E_QV$, and
$H=P-Q=d(H_+-H_-)$; if $d=0$ the result is immediate.
Since $\E_Q(UV)=mn$, the exact identity is
\[
 \Delta_P=\int(U-m)(V-n)\,dH
 -\left(\int U\,dH\right)\left(\int V\,dH\right).
\]
The two expectations of $(U-m)(V-n)$ under $H_+$ and $H_-$
lie in $\operatorname{conv}(S_{m,n})$, whose diameter equals the
diameter of $S_{m,n}$. Lemma~\ref{lem:two-chord-diameter}
therefore bounds the first term by $3\sqrt3\,d$.
The two remaining integrals have modulus at most $2d$ each, so
$|\Delta_P|\le3\sqrt3\,d+4d^2$.
The universal covariance inequality $|\Delta_P|\le1$ gives
our upper bound after taking suprema.

For a lower-bound construction put $s=\sqrt\delta$,
$a=e^{-2\pi i/3}$, and $b=e^{2\pi i/3}$.
Let $Q$ be the independent law of two unit-circle features,
each taking value $a$ with probability $s$ and $1$ with
probability $1-s$. Replace its mass $s^2$ at $(a,a)$ by the same
mass at $(b,b)$ to obtain $P$. The modified law is a
probability measure, and $\TV(P,Q)=s^2=\delta$.
To see the algebra behind the witness, put $m=n=1+s(a-1)$ and $H=P-Q$. Then
\[
 \int (U-m)(V-n)\,dH=s^2(b-a)(a+b-2m),
 \qquad \int U\,dH=\int V\,dH=s^2(b-a).
\]
Since $a+b=-1$, the covariance identity from the upper-bound argument gives
\[
 \Delta_P
 =-s^2(b-a)[3+2s(a-1)+s^2(b-a)],
 \qquad
 |\Delta_P|=3s^2(1-s)\sqrt{3+s^2}.
\]
For every fixed $T>0$, choose $t_1=t_2=T/\sqrt2$ and
real-valued feature coordinates $0$ and
$\pm2\pi\sqrt2/(3T)$, realizing phases $1,a,b$.
Hence $\Omega_T(\ep)$ is at least the claimed lower bound,
using Lemma~\ref{lem:huberintersection}.
For $\delta\le\delta_c$, the binary construction of
Theorem~\ref{thm:cleanoverlap} gives the additional bound
$\omega(\delta)$ (by the same frequency rescaling).
Finally, $\delta/\ep\to1$ as $\ep\downarrow0$ and
both principal bounds have first-order coefficient $3\sqrt3$.
\end{proof}

\begin{remark}[Scope of the first-order result]
The proposition resolves only the sharp \emph{first-order} behaviour of
$\Omega_T$ with unrestricted support, not its exact finite-$\ep$
profile. In particular, it does not improve the fixed-support
minimax theorem of Section~\ref{sec:minimax} without a separate
support-constrained argument. The two-chord/cardioid geometry is
classical; the originality of its application to this modulus
remains a separate prior-art question.
\end{remark}

\begin{lemma}[Strictly subunit overlap below the attainment threshold]\label{lem:strict-subcritical}
For fixed $T>0$, if $0\le\ep<\ep_c$, then $\Omega_T(\ep)<1$.  For every $T>0$, $\Omega_T(\ep)=1$ exactly when $\ep\ge\ep_c$, provided the clean support is unrestricted.
\end{lemma}
\begin{proof}
Write $\delta=\ep/(1-\ep)<\sqrt2-1$.  If the strict inequality failed, we could choose clean laws $P_k$ and independent laws $Q_k$ with $\TV(P_k,Q_k)\le\delta$ and $D_T(P_k)\to1$.  For each $k$ choose a maximizing frequency (the frequency ball is compact) and push $P_k,Q_k$ forward under the two scalar unit-modulus features into $\mathbb T^2$.  Their image laws are $\mu_k$ and $\alpha_k\otimes\beta_k$ and their total-variation distance is at most $\delta$.  Compactness of the feature torus yields subsequential weak convergence $\mu_k\Rightarrow\mu$ and $\alpha_k\otimes\beta_k\Rightarrow\alpha\otimes\beta$.  Covariance is continuous for bounded continuous unit-circle features, and total variation is lower semicontinuous under weak convergence.  Consequently $|\Cov_\mu(U,V)|=1$ but $\TV(\mu,\alpha\otimes\beta)\le\delta<\sqrt2-1$, contradicting the feature-space lower bound $\TV(\mu,\alpha\otimes\beta)\ge\sqrt2-1$ proved in the necessity part of Theorem~\ref{thm:cleanoverlap}, which only assumes unit-modulus features and covariance modulus one.  For any $T>0$, the explicit attaining pair in that theorem can be spatially rescaled so that the same phase configuration occurs at a frequency of Euclidean norm $T$.
\end{proof}

\section{Robust fixed-geometry minimax separation}\label{sec:minimax}
Assume $R_0\ge\sqrt2$ and $T\ge\pi/\sqrt2$.  For this two-block bounded-support experiment write $\rho^{\mathrm{Rad}}_{n,R_0}(\gamma)=3u_n(\gamma/3;T,R_0)$; all radii in the minimax upper bound below refer to $R_0$, not to a free support parameter $R$.  Let $\mathcal P_{R_0}$ be the two-block laws supported in the Euclidean ball of radius $R_0$, and let $\mathcal P_{0,R_0}$ be the independent ones.  Contaminating laws are also taken from $\mathcal P_{R_0}$.

For fixed $0<\alpha,\beta<1$, $\alpha+\beta<1$, define $\delta^*_{n,\ep}(\alpha,\beta)$ to be the infimum of all $s\in[0,1]$ for which there exists a test with type-I error at most $\alpha$ uniformly over
\[
 \bigcup_{P\in\mathcal P_{0,R_0}}\Hub_\ep(P)
\]
and type-II error at most $\beta$ uniformly over all observed Huber laws whose clean source $P$ satisfies $D_T(P)>s$.

For two blocks,
\begin{equation}\label{eq:tv6}
 |D_T(P)-D_T(Q)|\le6\TV(P,Q).
\end{equation}
Indeed the joint characteristic function changes by at most $2\TV$, each marginal characteristic function by at most $2\TV$, and \eqref{eq:telescoping} completes the estimate.

For $0\le\ep<\ep_c$, put
\[
 \ell(\ep)
 =\omega\!\left(\frac\ep{1-\ep}\right).
\]

\paragraph{Why independence is not needed in the comparison.}
The null envelope bounds the contamination-dependent part of the mixture
identity.  That part has the same form whether or not the clean law is
independent.  Keeping the clean defect as a separate term and using the
reverse triangle inequality improves the separation bound without changing
the statistical experiment.

\begin{lemma}[A Huber comparison valid for dependent clean laws]\label{lem:huber-dependent-comparison}
For two blocks, every clean law $P$, every contaminating law $Q$, and
$M=(1-\ep)P+\ep Q$ satisfy
\[
 \boxed{D_T(M)\ge(1-\ep)D_T(P)-b_{\mathrm{null}}(\ep).}
\]
The right-hand side need not be positive; no independence assumption
is made on $P$.
\end{lemma}
\begin{proof}
At each frequency put $u_0=\E_PU$, $v_0=\E_PV$,
$u=\E_QU$, and $v=\E_QV$. Direct expansion yields
\[
 \Delta_M=(1-\ep)\Delta_P+\ep\Delta_Q
       +\ep(1-\ep)(u-u_0)(v-v_0).
\]
The last two terms have modulus at most
\[
 \ep\bigl[\sqrt{(1-|u|^2)(1-|v|^2)}
    +(1-\ep)(1+|u|)(1+|v|)\bigr]
 \le b_{\mathrm{null}}(\ep),
\]
where the final scalar maximization is precisely the one used in
Theorem~\ref{thm:envelope}; it only needs $|u_0|,|v_0|\le1$.
Apply the reverse triangle inequality and take the supremum.
\end{proof}

\begin{theorem}[Robust fixed-geometry separation]\label{thm:minimax}
For $0\le\ep<\ep_c$,
\[
 \boxed{
 \max\{\ell(\ep),\underline r_n(\alpha,\beta)\}
 \le\delta^*_{n,\ep}(\alpha,\beta)
 \le
 \min\left\{1,
 \frac{2b_{\mathrm{null}}(\ep)
 +\rho_{n,R_0}^{\mathrm{Rad}}(\alpha)
 +\rho_{n,R_0}^{\mathrm{Rad}}(\beta)}{1-\ep}
 \right\}.}
\]
For $\ep_c\le\ep\le1$,
\[
 \boxed{\delta^*_{n,\ep}(\alpha,\beta)=1.}
\]
Consequently, for fixed $T,R_0,\alpha,\beta$,
\[
 \boxed{
 \delta^*_{n,\ep}(\alpha,\beta)
 =\Theta(\ep+n^{-1/2})}
\]
as $n\to\infty$ and $\ep\downarrow0$.
\end{theorem}
\begin{proof}
For the upper bound, reject when
\[
 \widehat D_T>
 b_{\mathrm{null}}(\ep)+\rho_{n,R_0}^{\mathrm{Rad}}(\alpha).
\]
Theorem~\ref{thm:envelope} and Theorem~\ref{thm:fixedwindow} control the null.  Under an alternative observation $M=(1-\ep)P+\ep Q$,
Lemma~\ref{lem:huber-dependent-comparison} gives
\[
 D_T(M)\ge(1-\ep)D_T(P)-b_{\mathrm{null}}(\ep).
\]
A second application of Theorem~\ref{thm:fixedwindow}, now with
failure probability $\beta$, yields the improved sufficient
separation displayed in the theorem.

For the sampling lower bound, fix any strict threshold $s<\underline r_n$ and choose a Rademacher alternative with $\rho\in(s,\underline r_n)$ (or $\rho\in(s,1)$ if $\underline r_n=1$).  If $r_n\le1$, the strict $\chi^2$--total-variation bound gives $\TV(P_\rho^{\otimes n},P_0^{\otimes n})<c_{\alpha,\beta}=1-\alpha-\beta$.  If $r_n>1$, then necessarily $n\le2$ and Theorem~\ref{thm:sampling} gives $\TV(P_1^{\otimes n},P_0^{\otimes n})=1-2^{-n}<c_{\alpha,\beta}$.  For $0\le\rho\le1$, $P_\rho$ is the image of $P_1$ under a binary symmetric channel that independently flips its second sign with probability $(1-\rho)/2$; the same channel fixes $P_0$.  Total-variation contraction under this channel, including its $n$-fold product, yields $\TV(P_\rho^{\otimes n},P_0^{\otimes n})\le1-2^{-n}<c_{\alpha,\beta}$.  Thus in both cases a level-$\alpha$ test has power strictly below $1-\beta$, so no such $s$ is feasible.  Every clean law belongs to its own Huber neighbourhood.  The clean-overlap lower bound follows from Theorem~\ref{thm:cleanoverlap}, because the same observed law must simultaneously satisfy the null type-I constraint and the alternative power requirement.  This is the same observational indistinguishability mechanism that underlies the general Huber-modulus lower bound of Chen, Gao, and Ren~\cite[Theorem~3.2]{ChenGaoRen}.

If $\ep\ge\ep_c$, Theorem~\ref{thm:cleanoverlap} supplies a nonidentifiable clean alternative with $D_T=1$.  Therefore every strict threshold $s<1$ is impossible.  Since $D_T\le1$ for two unit-modulus features, the alternative class at $s=1$ is empty, proving equality.

The upper bound may be the trivial value $1$ even below $\ep_c$.
Ignoring sampling radii, it becomes trivial for $0\le\ep<1/2$
when $8\ep\ge1$, that is, at $\ep\ge1/8$.  The strict bound $\Omega_T(\ep)<1$ in Lemma~\ref{lem:strict-subcritical} does not, by itself, prove $\delta^*_{n,\ep}<1$ in this range; that is a testing question.

Finally,
\[
 \ell(\ep)\asymp\ep,
 \qquad
 \underline r_n\asymp n^{-1/2},
 \qquad
 \frac{2b_{\mathrm{null}}(\ep)}{1-\ep}\asymp\ep
\]
near the origin.
\end{proof}

\paragraph{How the unrestricted-support construction enters the testing model.}
The sharp first-order overlap witness above was proved without a support
constraint, so it cannot automatically be used in the bounded-support
minimax theorem.  The extra hypothesis below is a sufficient geometric
condition that places the explicit witness inside the permitted ball.
No necessity or optimality of this support threshold is claimed.

\begin{corollary}[Additional finite-support overlap witness]\label{cor:wide-geometry-overlap}
Suppose in addition that $R_0T\ge4\pi/3$. For
$0<\ep<\ep_c$, with $\delta=\ep/(1-\ep)$, the minimax lower
bound in Theorem~\ref{thm:minimax} can be strengthened to
\[
 \delta^*_{n,\ep}(\alpha,\beta)\ge
 \max\bigl\{\ell(\ep),\,\underline r_n(\alpha,\beta),
 3\delta(1-\sqrt\delta)\sqrt{3+\delta}\bigr\}.
\]
At fixed such geometry this yields, in the regime of large $n$ then
small $\ep$, a first-order lower coefficient $3\sqrt3$ in place of
that of the binary-only witness. The exact minimax constant remains
unknown.
\end{corollary}
\begin{proof}
The construction in Proposition~\ref{prop:sharp-overlap-slope}
uses phase coordinates $0$ and $\pm2\pi\sqrt2/(3T)$ in each
scalar block at frequency $(T/\sqrt2,T/\sqrt2)$. Its full support
lies in a Euclidean ball of radius $4\pi/(3T)\le R_0$.
The two clean laws have total variation exactly
$\delta$, hence have intersecting Huber neighbourhoods by
Lemma~\ref{lem:huberintersection}. The common observed law can be constructed from $P\vee Q$ and the leftover mass placed on these same atoms. Therefore both contaminating laws also stay inside the support ball, as required by the statistical experiment. Any test must have the same
observed law under the null and this alternative; since
$\alpha+\beta<1$, separation below its clean $D_T$ is impossible.
Combine this with Theorem~\ref{thm:minimax}.
\end{proof}

\subsection*{Complete-row replacement: the second contamination experiment}
\paragraph{Core idea for complete-row corruption.}
This experiment is different from a Huber mixture: an adversary is allowed
to see and replace a bounded number of whole observations.  Its upper
bound follows from deterministic row sensitivity plus the clean
concentration inequality.  Its lower bound uses a Huber construction only
as a restricted randomized adversary; a binomial truncation makes the
construction respect the deterministic replacement budget.  These two
mechanisms recover the correct order, but not the exact leading constant.

Following the sensitivity-plus-concentration framework of Schrab and Kim~\cite[Algorithm~1 and Theorem~2]{SchrabKim} for robust kernel MMD/HSIC tests, we work here with the supremum-CF functional $D_T$. The model of adversarial row replacement is shared; our CF-specific ingredients are the sensitivity constant and the clean-overlap pair from Theorem~\ref{thm:cleanoverlap}. The resulting rate is therefore presented as an adaptation to this functional, not as an entirely new robust-testing principle.

\begin{theorem}[Matching-order row-replacement minimax separation]\label{thm:row-minimax-order}
Stay in the two-block bounded-support experiment of
Theorem~\ref{thm:minimax}. Let an adversary, possibly randomized and
data-dependent, replace at most $\lfloor\eta n\rfloor$ complete rows
of an iid clean sample by points in the support ball. Define
$\delta^{*,\mathrm{row}}_{n,\eta}(\alpha,\beta)$ by the same type-I
and type-II requirements as for $\delta^*_{n,\ep}$, but with this
row-replacement experiment.
For all $n\ge1$ and $0\le\eta\le1$,
\[
 \underline r_n(\alpha,\beta)
 \le\delta^{*,\mathrm{row}}_{n,\eta}(\alpha,\beta)
 \le \min\bigl\{1,12\eta+
 \rho^{\mathrm{Rad}}_{n,R_0}(\alpha)
 +\rho^{\mathrm{Rad}}_{n,R_0}(\beta)\bigr\}.
\]
Furthermore, for $0<\eta<2\ep_c$, if
$\tau_n=\exp(-n\eta/6)$ satisfies
$\alpha+\beta+2\tau_n<1$, then
\[
 \delta^{*,\mathrm{row}}_{n,\eta}(\alpha,\beta)
 \ge\ell(\eta/2).
\]
Consequently, for fixed $T,R_0,\alpha,\beta$ and
$n\to\infty$, $\eta\downarrow0$ (without requiring $n\eta\to\infty$),
\[
 \boxed{\delta^{*,\mathrm{row}}_{n,\eta}(\alpha,\beta)
 =\Theta(\eta+n^{-1/2}).}
\]
This gives the order, not a sharp row-adversarial constant.
\end{theorem}
\begin{proof}
The original sample statistic concentrates around $D_T(P)$ with
error $\rho^{\mathrm{Rad}}_{n,R_0}$, and
Proposition~\ref{prop:rows} shows that every allowed adversary
shifts the statistic by at most $2(d+1)\eta=6\eta$ for two blocks.
Reject when the contaminated statistic exceeds
$6\eta+\rho^{\mathrm{Rad}}_{n,R_0}(\alpha)$.
Then the clean null has type-I error at most $\alpha$, and a clean
alternative with $D_T(P)>12\eta+\rho_{n,R_0}^{\mathrm{Rad}}(\alpha)+
\rho_{n,R_0}^{\mathrm{Rad}}(\beta)$
has type-II error at most $\beta$. The sampling lower bound in
Theorem~\ref{thm:minimax} applies with the zero-replacement adversary.

For the contamination lower bound put $\ep'=\eta/2$.
Theorem~\ref{thm:cleanoverlap} supplies clean laws
$P$ (alternative) and $Q$ (independent) supported on $\{-1,1\}^2$ whose Huber neighbourhoods
at radius $\ep'$ contain the same observed law $M$. The intersection construction may put all its remaining mass on these same atoms, so the contaminating distributions satisfy the support restriction. We have
$D_T(P)=\ell(\ep')$. In each of these two clean experiments, obtain
iid $M$ rows by independently marking each clean observation with
probability $\ep'$ and replacing a marked row by an independent draw
from the corresponding Huber contaminating law.
The number $H$ of marked rows is binomial with mean $n\eta/2$.
If $H>\eta n$, instead perform no replacement; this defines a legal
adversary. A Chernoff bound gives
$\Pr\{H>\eta n\}\le\exp(-n\eta/6)=\tau_n$.
Each of the two legal row-contamination output laws is within total
variation $\tau_n$ of $M^{\otimes n}$, so their mutual total variation
is at most $2\tau_n$. If a test satisfied both error requirements
below the clean separation $\ell(\ep')$, its power difference
would be at least $1-\alpha-\beta>2\tau_n$, a contradiction.

When $n\eta$ exceeds a fixed constant (depending on
$\alpha+\beta$), this bound supplies a multiple of $\eta$ for all
small $\eta$. For smaller $n\eta$, the sampling lower bound is
already of order $n^{-1/2}$ and dominates $\eta=O(n^{-1})$.
The upper bound and these two regimes prove the final order claim.
\end{proof}

\section{Scope, interfaces and open questions}\label{sec:scope}
The fixed-window theory separates three mechanisms.

First, the unrestricted empirical supremum is structurally overexpressive and reaches the population ceiling on generic even samples.  Second, ordinary sampling on a fixed window costs $n^{-1/2}$.  Third, Huber contamination has two different geometries: the sharp observed-null envelope and the larger clean-law overlap modulus.  The contact bifurcation of the first occurs at $\ep=1/2$, whereas complete clean-law collapse already occurs at
\[
 1-1/\sqrt2.
\]

The following questions remain open (some have been settled only to first order or up to rates).

\begin{enumerate}
\item Determine the exact finite-contamination clean-overlap modulus, beyond the sharp first-order result.  The candidate four-atom envelope remains a conjecture, not a theorem.
\item Determine sharp rates and adaptive choices for growing windows $T_n$.  Strong consistency on growing windows is already known~\cite[Proposition~2]{Daniusis}; the sharp rate problem is distinct.
\item Determine sharp constants and the complete finite-$\eta$ row-replacement minimax profile beyond the established $\Theta(\eta+n^{-1/2})$ order.
\item Determine the sharp odd-sample deficit for $d\ge3$, including whether a matching $N^{-2}$ lower estimate holds.
\item Extend the exact contaminated-null envelope to three or more blocks, separating the sharp population bound from attainability under contamination.
\item Determine the exact leading minimax contamination constant in the bounded-support two-block testing problem; the present lower and upper slopes need not match.
\item Determine rates under growing dimension, support radius or smoothness classes.
\end{enumerate}

The companion statistical-estimation paper studies a different observation model and does not use Theorem~\ref{thm:fixedwindow} as a proof dependency.  Simultaneous Walsh confidence bands, rational-parameter exact-recovery sample complexity, and finite-alphabet guessing bounds are not part of the present testing article.  Weighted $L^2$/MMD asymptotics and unbiased $U$-statistics are also left to a separate statistical line.

Empirical-characteristic-function independence tests have a classical history~\cite{Csorgo}.  The maximum-norm CF dependence functional is studied directly by Daniu\v{s}is et al.~\cite{Daniusis}.  General Huber decision theory and robust two-point testing are developed by Chen, Gao and Ren~\cite{ChenGaoRen}; recent work compares binary testing complexity across Huber, subtractive and total-variation contamination models~\cite{VallinayagamPensiaJog}.  Robust kernel independence tests under the same complete-row corruption model obtain minimax results for MMD/HSIC functionals~\cite{SchrabKim}. Our row-replacement argument adapts this established statistical template to the supremum-CF functional and uses a specific clean-overlap construction for its lower bound; no superiority or first-discovery claim is made.

\section*{AI-assisted preparation}

AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}